\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage[textwidth=150mm,top=26mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage{xcolor}

\definecolor{navy}{HTML}{174A82}
\definecolor{pine}{HTML}{006051}
\definecolor{wine}{HTML}{78283A}

\usepackage[colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=wine,
  pdftitle={A Sharp Rank Bound for the Matrix LASSO},
  pdfauthor={Samuil Petkov}]{hyperref}
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\rank}{\operatorname{rank}}

\allowdisplaybreaks[2]
\title{\textbf{A Sharp Rank Bound for the Matrix LASSO}}
\author{Samuil Petkov}
\date{29 December 2026}
\begin{document}
\maketitle

\begin{abstract}
The matrix LASSO can return a matrix of higher rank than the target,
even with exact data. For a target of rank $r$ and an integer $k>r$,
we determine the largest restricted isometry constant of order $r+k$
that guarantees a unique minimizer of rank less than $k$.
The noiseless threshold is $\sqrt{1-r/k}$, including equality.
We also give the sharp threshold under a bound on the operator norm
of the noise mapped back to matrix space. For each larger distortion
below one, we construct a positive definite quadratic loss with a
unique minimizer of rank $k$.
\end{abstract}


\section{How many singular values can survive?}

Suppose we observe a matrix $Y$ with just one nonzero singular
value. Can a fit to these exact data have rank two? The nuclear
norm is the sum of the singular values. Adding a penalty on this
sum to the usual sum of squared errors shrinks the one nonzero
singular value and leaves the others zero
\cite[Theorem~2.1]{cai}. If the loss gives some directions more
weight than others, a second singular value can appear.
How unequal must the weights be? For a positive definite quadratic
loss, the ratio of the largest weight to the smallest must exceed
$3+2\sqrt{2}$. At every larger ratio we can construct such an example
(Section~\ref{sec:condition}).

\subsection{Measurements and rank}

Let $\mathcal M=\mathbb R^{d_1\times d_2}$ with inner product
$\langle B,C\rangle=\operatorname{tr}(B^\top C)$.
Denote the Frobenius norm by $\|\cdot\|_F$ and write
$\sigma_1(B)\ge\sigma_2(B)\ge\cdots$ for the singular values.
The operator and nuclear norms are $\|B\|=\sigma_1(B)$
and $\|B\|_*=\sum_i\sigma_i(B)$.

A linear map $\mathcal A\colon\mathcal M\to\mathbb R^m$ gives
the observations $y=\mathcal A Y+\xi$, where $\xi$ is the
measurement error. For a fixed $\lambda>0$, the matrix LASSO
\cite{candes} minimizes
\begin{equation}\label{eq:data}
  \frac12\|\mathcal A X-y\|_2^2+\lambda\|X\|_*
  \qquad (X\in\mathcal M).
\end{equation}
We minimize over matrices of all ranks. For a target of rank $r$ we
want to rule out estimates of rank $k$ or higher, where $1\le r<k\le\min(d_1,d_2)$.

Suppose $\|\mathcal A^*\xi\|\le\lambda\varepsilon$ for a given
$0\le\varepsilon<1$. Here $\mathcal A^*$ is the adjoint for
the Frobenius and Euclidean inner products. This noise bound
controls the linear term in the loss. To control the quadratic
term we use restricted isometry \cite{recht}, with the squared-norm
convention. At order $s$
and distortion $\delta\in[0,1)$, this means that every matrix
$D$ of rank at most $s$ satisfies
\begin{equation}\label{eq:rip}
 (1-\delta)\|D\|_F^2\le\|\mathcal A D\|_2^2\le(1+\delta)\|D\|_F^2.
\end{equation}
Denote the least such distortion by $\delta_s$ whenever one exists.

\begin{theorem}\label{th:main}
Fix $r,k,\lambda,\varepsilon$ as above. Suppose $\rank Y=r$ and
$\|\mathcal A^*\xi\|\le\lambda\varepsilon$. Define
\begin{equation}\label{eq:threshold}
 \delta_*=
 \sqrt{\frac{(k-r)(1-\varepsilon)^2}
  {r(1+\varepsilon)^2+(k-r)(1-\varepsilon)^2}}.
\end{equation}
If \eqref{eq:rip} holds at order $r+k$ with $\delta\le\delta_*$,
then \eqref{eq:data} has a unique minimizer and its rank is
strictly less than $k$.

For every $\delta_*<\delta<1$ there are $\mathcal A,Y,\xi$ in
the given matrix dimensions for which $\delta_{r+k}=\delta$,
$\rank Y=r$ and $\|\mathcal A^*\xi\|=\lambda\varepsilon$,
and the unique minimizer has rank $k$. These examples use
$m=d_1d_2$ measurements and satisfy \eqref{eq:rip} at every order.
\end{theorem}

The guarantee is uniform over the number of measurements.
The examples show sharpness of the constant at the stated order.
They do not determine the smallest possible order or the best
constant for each fixed smaller measurement count.

With no noise, \eqref{eq:threshold} becomes
$\delta_*=\sqrt{1-r/k}$. Taking $k=r+1$ shows that
$\delta_{2r+1}\le1/\sqrt{r+1}$ precludes any increase in rank.
The rank can decrease, since we impose no lower bound on
the nonzero singular values of $Y$.

\subsection{Comparison with earlier estimates}

McRae \cite[Theorem~1]{mcrae} proves uniqueness and a rank bound of
$(1+25u^2)r$ when
\[
 u=\delta_{2r}+\|\mathcal A^*\xi\|/\lambda\le1/16 .
\]
His theorem requires restricted isometry only at order $2r$.
In Theorem~\ref{th:main} the required order grows with the rank
we wish to exclude. For example, with $k=2r$ and
$\varepsilon=1/3$, the condition is $\delta_{3r}\le1/\sqrt5$.
This permits noise beyond the small-noise range above.

Bach \cite{bach} studies consistency of the estimated rank.
For positive semidefinite matrices, Yang, Song, Shen and Ma
\cite[Theorem~2]{yang} give an exact rank guarantee under
additional bounds involving the signal, conditioning and penalty.
Agterberg and Vidal \cite[Theorem~2]{agterberg} obtain rank at most $r$
in a positive semidefinite sensing model by proving agreement
with a factored estimator under their statistical assumptions.

A bound on the solution rank also matters for factored algorithms.
McRae and Zhang \cite[Theorem~4]{mcraezhang} use the existence of
a convex optimum of sufficiently low rank in an exact optimality result.
Zhang \cite[Theorem~2 and Remark~5]{zhang} bounds the estimation
error of global minimizers, including those of the convex problem.
A small error still allows extra singular values of arbitrarily
small size. Here we bound the rank itself.

There is a related constant in a vector problem. For a signal
with $r$ nonzero entries, Chen and Ge \cite[Theorem~3.1 in the preprint]{chen}
consider the first $j$ indices chosen by generalized orthogonal
matching pursuit from noiseless data. An isometry constant strictly
below $\sqrt{j/(r+j)}$ at order $r+j$ ensures that at least one
of the chosen indices belongs to the support of the signal.
The same fraction occurs in \eqref{eq:threshold} at zero noise
when $j=k-r$. Here the isometry order is $r+k$, and the conclusion
includes the endpoint.

\section{A certificate for the rank bound}\label{sec:path}

Put $H=\mathcal A^*\mathcal A$ and $E=\mathcal A^*\xi/\lambda$.
Expanding the square in \eqref{eq:data} and dropping
$\|\xi\|_2^2/2+\lambda\langle E,Y\rangle$ gives the objective
\begin{equation}\label{eq:objective}
 F_H(X)=\tfrac12\langle X-Y,H(X-Y)\rangle+
          \lambda\bigl(\|X\|_*-\langle E,X\rangle\bigr).
\end{equation}
We prove the rank bound for any self-adjoint positive
semidefinite $H$ on $\mathcal M$ with $\langle D,HD\rangle$
in place of $\|\mathcal A D\|_2^2$ in \eqref{eq:rip}, and any
$E$ with $\|E\|\le\varepsilon$. In this formulation we can vary
$H$ while keeping $E$ fixed.

\subsection{One certificate for all minimizers}

Join the identity operator to $H$ by
$H_t=(1-t)I+tH$ for $0\le t\le1$.
For any minimizer $X$ of $F_{H_t}$ define
\begin{equation}\label{eq:cert}
 D=(Y-X)/\lambda,\qquad W=H_tD+E.
\end{equation}
The optimality condition says that $W$ is a subgradient of the
nuclear norm at $X$, meaning that
\[
  \|B\|_*\ge\|X\|_*+\langle W,B-X\rangle
  \qquad\text{for all }B\in\mathcal M .
\]
Indeed, compare $X$ with $X+h(B-X)$ for $0<h<1$.
By convexity the nuclear norm increases by at most
$h(\|B\|_*-\|X\|_*)$. Divide the objective difference by
$\lambda h$ and let $h$ decrease to zero to obtain the inequality.
Conversely, using the inequality in the objective difference
$F_{H_t}(B)-F_{H_t}(X)$ leaves a nonnegative quadratic lower bound.

By duality \cite{watson} the subgradient condition amounts to
\begin{equation}\label{eq:dual}
 \|W\|\le1,\qquad \langle W,X\rangle=\|X\|_* .
\end{equation}
We call $W$ the certificate. To see the equivalence, test the
subgradient inequality at $0$ and $2X$ to get equality in the
pairing. The remaining condition is
$\langle W,B\rangle\le\|B\|_*$ for all $B$, equivalent to the
norm bound by expanding $B$ in singular vectors.

A matrix $W$ of operator norm at most one is a contraction.
For such a matrix put
$\mathcal S(W)=\ker(I-W^\top W)$. This is the space of vectors
whose length $W$ preserves. If $X$ has a positive singular value
with right and left singular vectors $v_i,u_i$, then
$u_i^\top Wv_i\le1$. Equality in \eqref{eq:dual} forces
$Wv_i=u_i$ for each such pair. Since $W^\top$ is also a contraction,
$W^\top u_i=v_i$. Writing $\operatorname{row}(X)$ for the row space, we obtain
\begin{equation}\label{eq:row}
 \operatorname{row}(X)\subseteq\mathcal S(W),\qquad
 W^\top X=|X|,\qquad |X|=(X^\top X)^{1/2}.
\end{equation}
In particular the dimension of $\mathcal S(W)$ bounds the rank
of $X$. This dimension may exceed the rank, which is the issue at
$\delta=\delta_*$.

\begin{lemma}\label{lem:cert}
For every $t$ a minimizer exists. The certificate $W_t$ is common
to all minimizers at $t$ and is continuous in $t$.
If $\dim\mathcal S(W_1)\le k$, the final minimizer is unique.
\end{lemma}
\begin{proof}
The tilted penalty in \eqref{eq:objective} is at least
$\lambda(1-\varepsilon)\|X\|_*$. Comparison with $F_{H_t}(0)$
puts every minimizer in one compact ball and gives existence.
If $X_1,X_2$ are minimizers, put $B=X_1-X_2$.
The value at their midpoint is at most the minimum minus
$\langle B,H_tB\rangle/8$, by convexity of the penalty.
Thus $H_tB=0$ by positive semidefiniteness, giving a common
$W_t$ in \eqref{eq:cert}.

For any sequence $t_n\to t$, every converging subsequence of
minimizers has a limit minimizing $F_{H_t}$ by continuity of
the objective in both variables. Compactness and uniqueness of
the certificate now give $W_{t_n}\to W_t$.
Finally, at $t=1$ the rows of $B$ belong to $\mathcal S(W_1)$
by \eqref{eq:row}. If this space has dimension at most $k$, the
lower bound in \eqref{eq:rip} and $HB=0$ give $B=0$.
\end{proof}

\subsection{First contact}

At $t=0$, completing the square gives singular value shrinkage
of $Y+\lambda E$ with threshold $\lambda$ \cite{cai}. Each singular value
$z$ becomes $\max\{z-\lambda,0\}$. Hence $W_0$
is obtained from $Y/\lambda+E$ by replacing every singular value
above one by one. Since $Y$ has rank $r$, the variational principle
applied on $\ker Y$ gives
$\sigma_{r+1}(W_0)\le\varepsilon<1$.

If the $k$th singular value of $W_t$ stays below one, the result
follows from \eqref{eq:row} and Lemma~\ref{lem:cert}. Otherwise
take the first $t$ for which $\sigma_k(W_t)=1$.
Such a first time exists by continuity and is positive.

Take a sequence of minimizers at times increasing to $t$ from below.
Their ranks are less than $k$. A convergent subsequence gives a
minimizer $X$ at $t$ of rank at most $k-1$, since this rank
constraint is closed. Put $W=W_t$ and choose a $k$-dimensional
subspace $S$ with
\[
 \operatorname{row}(X)\subseteq S\subseteq\mathcal S(W).
\]
We call this event first contact. The remaining question is how
much the quadratic loss must change before it can occur.

\section{The angle forced by first contact}\label{sec:angle}

At first contact let $D$ be as in \eqref{eq:cert}.
We have $D\ne0$, since otherwise $W=E$ has norm less than one.
For each subspace $T\subseteq\mathbb R^{d_2}$ write $P_T$
for the orthogonal projection onto $T$. Take
$V=S+\operatorname{row}(Y)$ and put
\[
 Z=(H_tD)P_V=(W-E)P_V .
\]
The following bound is where the order $r+k$ enters.

\begin{lemma}\label{lem:compression}
For every subspace $V'$ containing $\operatorname{row}(D)$
with $\dim V'\le r+k$,
\[
 \|(H_t D-D)P_{V'}\|_F\le t\delta\|D\|_F .
\]
In particular $\|Z-D\|_F\le t\delta\|D\|_F$.
\end{lemma}
\begin{proof}
Right multiplication by $P_{V'}$ is the orthogonal projection
of $\mathcal M$ onto the matrices with rows in $V'$. Every
matrix in that linear space has rank at most $r+k$. By
\eqref{eq:rip} the compression of $H_t-I$ to this space is
self-adjoint with all Rayleigh quotients in $[-t\delta,t\delta]$.
Its operator norm in the Frobenius metric is at most $t\delta$.
Apply the compressed operator to $D$. For $V'=V$ the row condition
holds by construction and $\dim V\le k+r$.
\end{proof}

The lemma bounds the part of $H_tD-D$ visible on $V'$. Restricted
isometry alone need not control the whole image. At the endpoint
we use the freedom to choose $V'$ a second time.

\subsection{Two components of the compressed image}

Write
\[
 d=D/\|D\|_F,\qquad c=\langle Z,d\rangle,\qquad R=Z-cd .
\]
Thus $R$ is perpendicular to $D$ and $c>0$ by
Lemma~\ref{lem:compression} and $t\delta<1$.
Set $j=k-r$, $a=1+\varepsilon$ and $b=1-\varepsilon$.

\begin{lemma}\label{lem:components}
At first contact we have
\[
 c\le a\sqrt r,\qquad \|R\|_F\ge b\sqrt j .
\]
Equality in the first estimate forces $\rank D\le r$.
Equality in the second forces $X$ to vanish on a
$j$-dimensional subspace of $S$.
\end{lemma}
\begin{proof}
Let $d_i$ be the singular values of $D$. The subgradient
inequality at $X$ and Mirsky's singular value inequality
\cite{mirsky,foucart} give
\begin{align}
 \langle W,D\rangle
 &\le(\|Y\|_*-\|X\|_*)/\lambda \notag\\
 &\le \sum_{i\le r}d_i-\sum_{i>r}d_i .\label{eq:mirsky}
\end{align}
For the second line, use
$\|Y-\lambda D\|_*\ge\sum_i|\sigma_i(Y)-\lambda d_i|$
and $\sigma_i(Y)=0$ for $i>r$.

For completeness, the singular value inequality used here follows
from the eigenvalue version by replacing each rectangular matrix
$B$ by the symmetric block matrix with off-diagonal blocks
$B,B^\top$ and zero diagonal blocks. Its eigenvalues are the
pairs $\pm\sigma_i(B)$ and any remaining zeros, so both sides
double. For symmetric matrices, add the spectral terms of their
difference one at a time. At each rank-one step all ordered
eigenvalues move in the same weak direction by the min--max
principle. Their total absolute change is the absolute trace of
that step. The triangle inequality and summation over the steps
give the desired bound.

Since $DP_V=D$ and $|\langle E,D\rangle|\le\varepsilon\|D\|_*$,
\eqref{eq:mirsky} implies
\begin{equation}\label{eq:parallel}
 c\|D\|_F
 =\langle W-E,D\rangle
 \le a\sum_{i\le r}d_i-b\sum_{i>r}d_i
 \le a\sqrt r\,\|D\|_F .
\end{equation}
Equality forces every $d_i$ with $i>r$ to vanish, since $b>0$.

For the other component, at least $j$ dimensions of $S$ lie in
$\ker Y$. Choose a $j$-dimensional subspace $J\subseteq S\cap\ker Y$
and put $U=WP_J/\sqrt j$. The restriction of $W$ to $J$ is
an isometry, so $\|U\|_F=1$ and $\|U\|_*=\sqrt j$.
By \eqref{eq:row} and $YP_J=0$,
\[
 \langle U,D\rangle=-\frac{\operatorname{tr}(P_J|X|)}
                                  {\lambda\sqrt j}\le0 .
\]
Since $J\subseteq V$ and $W$ preserves lengths on $J$,
$\langle U,Z\rangle=\sqrt j-\langle U,E\rangle\ge b\sqrt j$.
Consequently
\begin{equation}\label{eq:perp}
 \|R\|_F\ge\langle U,R\rangle
 =\langle U,Z\rangle-c\langle U,d\rangle\ge b\sqrt j .
\end{equation}
If equality holds then $R=b\sqrt j\,U$ and
$\operatorname{tr}(P_J|X|)=0$. Positivity of $|X|$ gives
$J\subseteq\ker |X|=\ker X$.
\end{proof}

\subsection{Why equality still excludes rank \texorpdfstring{$k$}{k}}

The squared distance from $d$ to the line spanned by $Z$ is
$1-c^2/\|Z\|_F^2$. The particular point $Z/\|D\|_F$ on that line
has distance at most $t\delta$ by Lemma~\ref{lem:compression}.
Thus Lemma~\ref{lem:components} gives
\begin{equation}\label{eq:angle}
 (t\delta)^2\ \ge\
 \frac{\|Z-D\|_F^2}{\|D\|_F^2}\ \ge\
 \frac{\|R\|_F^2}{c^2+\|R\|_F^2}\ \ge\
 \frac{jb^2}{ra^2+jb^2}=\delta_*^2 .
\end{equation}
If $\delta\le\delta_*$, first contact can occur only at
$t=1$ with $\delta=\delta_*$ and equality throughout.
Both component bounds must then be equalities.
In particular $X$ has rows in $S$ and vanishes on $J$, so
$\rank X\le k-j=r$.

We now have the rank bound for the limiting minimizer. To prove uniqueness we still need to control
the other directions on which $W$ might preserve length.
Set
\[
 L=\operatorname{row}(D)+J\subseteq V .
\]
By \eqref{eq:parallel}, $\dim L\le r+j=k$.
Also $Z=cd+b\sqrt j\,U$ has rows in $L$, so $(HD)P_L=Z$.
For any unit vector $v\perp L$, the subspace $L+\mathbb R v$
has dimension at most $k+1\le k+r$.
Applying Lemma~\ref{lem:compression} to this larger space gives
\[
 \delta^2\|D\|_F^2
 \ge \|(HD-D)P_{L+\mathbb R v}\|_F^2
 =\|Z-D\|_F^2+\|(HD)v\|_2^2 .
\]
By equality in \eqref{eq:angle} the first term already equals
the left-hand side. Hence $HD$ vanishes on $L^\perp$.
On this complement $W$ agrees with $E$, a strict contraction.
It follows that $\mathcal S(W)\cap L^\perp=\{0\}$, so
$\dim\mathcal S(W)\le k$. Lemma~\ref{lem:cert} now gives uniqueness.
This proves the guarantee in Theorem~\ref{th:main}.

\section{Examples at and above the threshold}\label{sec:examples}

We construct the target and the intended minimizer first.
Their difference determines one matrix direction. The optimality
condition prescribes its image under the loss operator. A reflection
gives a positive definite loss with the required distortion.

Recall that $j=k-r$, $a=1+\varepsilon$ and $b=1-\varepsilon$.
Choose $P,Q\in\mathcal M$ with ones in the first $r$ and the next
$j$ diagonal positions, respectively, and zeros elsewhere.
They are Frobenius orthogonal. Set
\[
 C=ra^2+jb^2,\qquad w=\frac C{ra},\qquad E=-\varepsilon P+\varepsilon Q .
\]
For a parameter $s\ge0$, let
\begin{align*}
 X&=\lambda(P+sQ), &Y&=\lambda(1+w)P,\\
 D&=(Y-X)/\lambda=wP-sQ, &Z&=aP+bQ .
\end{align*}
Then $\|E\|=\varepsilon$ and $Z+E=P+Q$ satisfies
\eqref{eq:dual} at $X$, including at $s=0$.
It remains to arrange $HD=Z$.

Define $\Delta(s)=\|Z-D\|_F/\|D\|_F$. Since $\|Z\|_F^2=C$
and $\langle Z,D\rangle=C-jbs$, we have
\[
 \Delta(s)^2=1+\frac{2jbs-C}{rw^2+js^2}.
\]
Thus $\Delta(0)^2=jb^2/C=\delta_*^2$ and
$\Delta(C/(2jb))=1$.
For any $\delta\in(\delta_*,1)$ continuity gives $s>0$ with
$\Delta(s)=\delta$. For $\delta=\delta_*$ take $s=0$.

The matrices $D$ and $B=(Z-D)/\delta$ have equal Frobenius norm
and are distinct, since their coefficients of $Q$ have different
signs when $s>0$ and only the second is nonzero at $s=0$.
Let $n=(D-B)/\|D-B\|_F$. The Householder reflection \cite{house}
\[
 \mathcal R(A)=A-2\langle n,A\rangle n
\]
takes $D$ to $B$, as $2\langle D-B,D\rangle=\|D-B\|_F^2$.
Consequently $H=I+\delta\mathcal R$ is positive definite and
$HD=Z$. The optimality condition holds and strict convexity gives
a unique minimizer. It has rank $k$ for $s>0$.
At $s=0$ its rank is $r$, although the certificate $P+Q$
has exactly $k$ unit singular values.

The eigenvalues of $H$ are $1-\delta$ on $\mathbb R n$ and
$1+\delta$ on its orthogonal complement. The plane spanned by
$P,Q$ contains $n$ and a nonzero vector orthogonal to $n$.
Every matrix in the plane has rank at most $k$. Thus both
extreme Rayleigh quotients are attained already at rank at most
$k$, certifying the exact isometry constant at order $r+k$.

To realize this loss with measurements, identify $\mathcal M$
isometrically with $\mathbb R^{d_1d_2}$ and take
$\mathcal A=H^{1/2}$ and $\xi=\lambda H^{-1/2}E$.
Then $\mathcal A^*\mathcal A=H$ and $\mathcal A^*\xi=\lambda E$.
This proves the converse in Theorem~\ref{th:main}.

\section{How unequal must the weights be?}\label{sec:condition}

Suppose now that $H$ is positive definite on the entire matrix
space. Its condition number is the ratio of its largest eigenvalue
to its smallest. Theorem~\ref{th:main} gives an exact criterion
in terms of this ratio at any scale.

\begin{corollary}\label{cor:kappa}
Fix $\ell>0$, $\kappa\ge1$ and the parameters of
Theorem~\ref{th:main}. Put $d_\kappa=(\kappa-1)/(\kappa+1)$.
If $d_\kappa\le\delta_*$, every self-adjoint $H$ with spectrum
in $[\ell,\kappa\ell]$ gives a unique minimizer of
\eqref{eq:objective} of rank less than $k$ whenever
$\rank Y=r$ and $\|E\|\le\varepsilon$.

There exist a self-adjoint $H$ with extreme eigenvalues
$\ell,\kappa\ell$ and matrices $Y,E$ with $\rank Y=r$ and
$\|E\|=\varepsilon$ for which the unique minimizer has rank $k$
if and only if
\begin{equation}\label{eq:jump}
 (k-r)(1-\varepsilon)^2
 < d_\kappa^2\bigl[r(1+\varepsilon)^2+(k-r)(1-\varepsilon)^2\bigr].
\end{equation}
Both extreme eigenvalues can then be attained by matrices
of rank at most $k$.
\end{corollary}
\begin{proof}
Divide $H$ and $\lambda$ by $c_0=\ell(\kappa+1)/2$,
leaving $E$ fixed. The objective is divided by $c_0$, and the
normalized spectral interval is $[1-d_\kappa,1+d_\kappa]$.
The rank bound follows from Sections~\ref{sec:path} and~\ref{sec:angle}.
For the converse, \eqref{eq:jump} means $d_\kappa>\delta_*$.
Use the construction of Section~\ref{sec:examples} with
$\delta=d_\kappa$ and penalty $\lambda/c_0$, then multiply
the loss operator and the penalty by $c_0$.
\end{proof}

Without noise the criterion is $k-r<kd_\kappa^2$.
For $r=1$ and $k=2$ this reduces to $d_\kappa>1/\sqrt2$,
or $\kappa>3+2\sqrt2$. Thus the strict inequality in the
opening example is necessary even if all the measurements
are exact.

\paragraph{Formal verification.}
The \href{https://github.com/SamPetkov/matrix-lasso-rank}{Lean~4.37.0 proofs}
cover the rank bound, the sharpness examples and the condition-number
criterion. They apply to linear maps between finite-dimensional real
inner product spaces. The formal proof constructs the sensing map
directly. Section~\ref{sec:examples} uses the positive square root instead.

\paragraph{Use of AI.}
I used OpenAI models to develop the rank bound and construct the
examples that show it is sharp. I also used them to write and check
the Lean proofs and to draft and revise the manuscript.

\end{document}